\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[nomath]{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Scalar lifts and the sign of a stringy Hodge number},pdfauthor={Taejun Kim}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\Ec}{E_c}
\newcommand{\hst}{h_{\mathrm{st}}}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/pdf/#1}{hexagon:#1}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\ind}{\mathbf 1}
\title{Scalar lifts and the sign of a stringy Hodge number}
\author{Taejun Kim}
\date{December 16, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $Y$ be the projectivization of a rank-two vector bundle on a
complex projective Gorenstein canonical fivefold $V$. When the stringy
$E$-function of $Y$ is polynomial, we express $\hst^{4,2}(Y)$ as
$\delta(V)+2a(V)$ and identify $\delta$ with a residue of the stringy
function of $V$. We realize $a$ as a weight-four Hodge multiplicity
on an open subset of a resolution and compute the correction for a
smaller prescribed open set.
Three scalar lifts of one projective action on the cubic exceptional
divisor of a sextic give identical contributions from the excluded
divisors. At genus $30$ the multiplicities $70,161,154$ straddle
$145/2$, giving $-5,177,163$. The normal lines vary. A separate
construction with interior blowups and nonample boundary gives $-5$
and $1$ with isomorphic neighbourhoods of the excluded divisors.
\end{abstract}

\section{A sign threshold}\label{sec:threshold}

How much of a resolution determines the sign of a stringy Hodge number?
In middle bidegree $(4,2)$ on a sixfold fibred in projective lines,
we compare one Hodge multiplicity with a threshold set by the exceptional divisors.

We work over $\CC$ with complex coefficients. Put $t=uv$.
The compactly supported Hodge--Deligne polynomial is
\[
 \Ec(A;u,v)=\sum_{i,p,q}(-1)^i
 h^{p,q}\bigl(\Gr^W_{p+q}H_c^i(A,\CC)\bigr)u^pv^q .
\]
The coefficient $[u^pv^q]\Ec(A;-u,-v)=(-1)^{p+q}[u^pv^q]\Ec(A;u,v)$
equals $h^{p,q}(A)$ for smooth projective $A$ and can be negative for open $A$.
We omit $(u,v)$ when understood and expand at the origin. We use
$\hst^{p,q}(V)=(-1)^{p+q}[u^pv^q]\Est(V;u,v)$ only when $\Est(V;u,v)$
is polynomial \cite[Definition~3.8]{bat}. The factor $(-1)^{p+q}$ is $+1$
at $(3,1)$ and $(4,2)$. With $v=t/u$, $[u^2]$ extracts the Laurent
coefficient of $u^2$ in $\Est(V;u,t/u)\in\CC(t)[u^{\pm1}]$
(the terms with $p-q=2$).

\begin{theorem}\label{thm:threshold}
Let $V$ be a complex projective Gorenstein canonical fivefold. Define
\begin{equation}\label{eq:def}
 a(V)=[u^3v]\Est(V;u,v),\qquad
 \delta(V)=[u^4v^2]\Est(V;u,v)-[u^3v]\Est(V;u,v).
\end{equation}
Fix any projective log resolution $f:M\to V$ with $M$ smooth and the
entire reduced exceptional locus a simple normal crossings divisor.
Delete from $M$ just the exceptional primes of strictly positive
discrepancy to obtain $U_+$. Then
\begin{equation}\label{eq:pure}
 a(V)=\dim\bigl(\Gr^W_4 H^4(U_+,\CC)\bigr)^{3,1}\ge 0 .
\end{equation}
Formula \eqref{eq:delta} computes $\delta(V)$ from the exceptional
primes and their pairwise intersections without assuming polynomiality.

For a rank-two vector bundle $\cE$ let $Y=\PP_V(\cE)$.
If $\Est(Y;u,v)$ is polynomial, then
\begin{equation}\label{eq:threshold}
 \boxed{\ \hst^{4,2}(Y)=\delta(V)+2a(V)\ },\qquad
 \delta(V)=[u^2]\Est(Y;u,-1/u).
\end{equation}
Under this hypothesis $\delta(V)$ is the residue of
$([u^2]\Est(V;u,t/u))\,dt$ at $t=-1$.
\end{theorem}

\begin{corollary}\label{cor:sign}
For two such projectivizations with polynomial stringy functions and
a common value $\delta$, their $(4,2)$ numbers have strictly opposite
signs if and only if
\begin{equation}\label{eq:strict}
 \min(a(V_1),a(V_2))<-\delta/2<\max(a(V_1),a(V_2)).
\end{equation}
Their difference is $2(a(V_2)-a(V_1))$ in the order second minus first.
Negativity requires $\delta<0$. In particular, it requires a pole of
$\Est(V;u,v)$ in the terms of exponent difference $p-q=2$.
\end{corollary}

The corollary follows from \eqref{eq:threshold}, with zero at the threshold.
The excluded divisors can fix $\delta$ while $a$ crosses the threshold.
In Theorem~\ref{thm:lifts} a scalar on the radial coordinate of a hypersurface
disappears on both divisors but changes $\dim H^{3,1}(W)^G$ on the
resolved fibre. By \eqref{eq:alpham} this dimension equals $[u^4v^2]\Ec(U_k)$.
In Theorem~\ref{thm:strong} even the excluded neighbourhoods agree
when we allow a nonample boundary on the fibre.

\paragraph{Context.}
Batyrev introduced the invariant and conjectured nonnegativity under
polynomiality \cite{bat}. Satriano and Usatine used a product with
$\PP^1$ to give a counterexample \cite{su}. Huang and Satriano
classified the universally nonnegative bidegrees \cite{hs}.
Our question concerns variation within a given bidegree with prescribed
geometric data. The proof uses Olano's argument for $(p,1)$
\cite{olano} and the description of partial complements by weights
as in \cite[\S2]{pure}. We distinguish the exceptional complement used
in the proof from the interior used for the comparison.

\section{The coefficient and its two interpretations}\label{sec:proof}

\subsection{Discrepancies and the functional equation}

Keep $f$ as in Theorem~\ref{thm:threshold}. In this section and the next write
$D=\operatorname{Exc}(f)_{\rm red}=\bigcup_{i\in R}D_i$.
Since $V$ is normal, $f$ is an isomorphism over
$V^\circ=V\setminus f(D)\subseteq V_{\rm reg}$ and
$\operatorname{codim}_V f(D)\ge2$. We do not require the strong log
resolution condition $V^\circ=V_{\rm reg}$ \cite[Definition~2.12]{gkkp}. Put
\[
 K_M=f^*K_V+\sum_{i\in R}d_iD_i,\quad d_i\in\ZZ_{\ge0},\qquad
 \phi_i(t)=\frac{t-1}{t^{d_i+1}-1}=(1+t+\cdots+t^{d_i})^{-1}.
\]
We denote discrepancies by $d_i$ to distinguish them from $a(V)$.
Set $I=\{i\in R:d_i>0\}$, $D_J=\bigcap_{i\in J}D_i$, $D_\varnothing=M$, and
$D_J^\circ=D_J\setminus\bigcup_{i\in R\setminus J} D_i$.
We count every component. Batyrev's formula
\cite[Definition~3.1 and Theorem~3.4]{bat} gives
\begin{equation}\label{eq:closed}
 \Est(V)=\sum_{J\subseteq R}\Ec(D_J^\circ)\prod_{i\in J} \phi_i
   =\Ec(M)+\sum_{\varnothing\ne J\subseteq I}
          \Ec(D_J)\prod_{i\in J}(\phi_i-1).
\end{equation}
Expand $\phi_i=1+(\phi_i-1)$ and collect the strata with labels containing $J$.
For $d_i=0$, $\phi_i-1=0$, but the closed sets retain the crepant divisors
and their overlaps.

For $i\in I$, $\phi_i-1=-t+\ind_{d_i=1}t^2+O(t^3)$.
Only single primes affect $(3,1)$, giving
\begin{equation}\label{eq:a}
 a(V)=h^{3,1}(M)-\sum_{i\in I}h^{2,0}(D_i).
\end{equation}
At $(4,2)$ each positive prime contributes
$-h^{3,1}(D_i)+\ind_{d_i=1}h^{2,0}(D_i)$ and each positive pair
contributes $h^{2,0}(D_i\cap D_j)$. Terms of depth at least three are
divisible by $t^3$. Duality and Hodge symmetry give $h^{4,2}(M)=h^{3,1}(M)$.
Subtracting $a(V)$ from $[u^4v^2]\Est(V)$ gives
\begin{equation}\label{eq:delta}
 \begin{split}
 \delta(V)={}&\sum_{i\in I}
   \bigl((1+\ind_{d_i=1})h^{2,0}(D_i)-h^{3,1}(D_i)\bigr)\\
 &+\sum_{\substack{i<j\\ i,j\in I}}h^{2,0}(D_i\cap D_j).
 \end{split}
\end{equation}

The pullback $\PP_M(f^*\cE)\to Y$ is a log resolution. Its relative
canonical bundle over $M$ comes from the relative canonical bundle
over $V$, so the discrepancies are unchanged. The projective bundle
is Zariski locally trivial on every stratum. In particular $Y$ is
Gorenstein canonical and
\begin{equation}\label{eq:bundle}
 \Est(Y)=(1+t)\Est(V),\qquad [u^4v^2]\Est(Y)=[u^4v^2]\Est(V)+[u^3v]\Est(V).
\end{equation}
This proves the coefficient identity whenever $\hst^{4,2}(Y)$ is defined.
Polynomiality of the full product requires cancellation of denominators
for every fixed $p-q$.

Put $\Est^{(2)}(V;t)=[u^2]\Est(V;u,t/u)$. Its constant term at $t=0$
is $c=[u^2v^0]\Est(V;u,v)$. Since $p-q=2$ forces $p+q$ even,
$[u^2]\Est(V;-u,-t/u)=\Est^{(2)}(V;t)$. In \eqref{eq:closed} each nonempty $D_J$ has
dimension $5-|J|$ and $\phi_i(1/t)-1=(\phi_i(t)-1)/t$. Duality on the
closed strata gives Batyrev's functional equation \cite[Theorem~3.7]{bat},
\[
 \Est(V;u,v)=t^5\Est(V;1/u,1/v)=t^5\Est(V;1/v,1/u).
\]
The last equality uses Hodge symmetry. Setting $v=t/u$ gives
$\Est^{(2)}(V;t)=t^3\Est^{(2)}(V;1/t)$. Thus by \eqref{eq:bundle},
\[
 \Est^{(2)}(Y;t)=[u^2]\Est(Y;u,t/u)=(1+t)\Est^{(2)}(V;t)=t^4\Est^{(2)}(Y;1/t).
\]
For the residue calculation assume
that $\Est^{(2)}(Y;t)$ is polynomial, as it is when $\Est(Y)$ is polynomial.
Its coefficients in ascending order, allowing zeros, are
\[
 (c,\ c+a,\ 2a+\delta,\ c+a,\ c).
\]
Consequently
\begin{equation}\label{eq:res}
 \Est^{(2)}(V;t)=c(1+t^3)+a\,t(1+t)+\frac{\delta\,t^2}{1+t},
 \quad \Res_{t=-1} \Est^{(2)}(V;t)\,dt=\Est^{(2)}(Y;-1)=\delta .
\end{equation}
When $\Est(Y)$ is polynomial, $\Est^{(2)}(Y;-1)=[u^2]\Est(Y;u,-1/u)$.
One must cancel in the full sum before setting $v=-1/u$. A pole at
$-1$ in some other exponent difference need not affect this residue.
In particular $\delta=0$ if $\Est(V)$ itself is polynomial.

\subsection{The exceptional Gysin map}\label{sec:gysin}

\begin{lemma}\label{lem:inj}
The sum of the Gysin maps from all exceptional prime divisors
\[
 \gamma_R:\ \bigoplus_{i\in R} H^{2,0}(D_i)\longrightarrow H^{3,1}(M)
\]
is injective. Each summand has the implicit Tate shift $(-1)$.
\end{lemma}
\begin{proof}
We use the residue argument of \cite[Proposition~3.3 and proof of
Theorem~B]{olano}. In the sheaf of logarithmic forms let $W_1$
denote forms with at most one logarithmic factor. The residue sequence is
\[
 0\longrightarrow\Omega_M^3\longrightarrow W_1\Omega_M^3(\log D)
    \xrightarrow{\ \mathrm{res}\ }\bigoplus_{i\in R}\Omega^2_{D_i}
    \longrightarrow0 ,
\]
with direct images to $M$ understood \cite[\S3.1]{del2}. The connecting
map on global sections is $\gamma_R$ up to the normalization of the
Tate twist. To see this, restrict to one summand, which gives the
residue sequence for $D_i$ alone. Dualizing into $K_M$ gives
\[
 0\to\Omega_M^2(\log D_i)(-D_i)\to\Omega_M^2
     \to\Omega_{D_i}^2\to0.
\]
For $D_i=(z=0)$ the wedge pairing identifies the first term with
the kernel of restriction, generated by terms divisible by $dz$ or
by $z$. Adjunction identifies the last term with
$\mathcal{E}xt^1_M(\Omega^2_{D_i},K_M)$. Serre duality thus makes the
connecting map transpose to $H^{2,4}(M)\to H^{2,4}(D_i)$, hence Gysin.

Canonical singularities are klt. By the extension theorem
\cite[Theorem~1.4]{gkkp}, $f_*\Omega_M^3$ is reflexive. A global
logarithmic form is regular on $M\setminus D\simeq V^\circ$.
Since $V\setminus V^\circ$ has codimension at least two, it extends
as a section of $f_*\Omega_M^3$. The two
forms on $M$ agree on a dense open, hence everywhere. Thus every
global section of $W_1$ has zero residue and the connecting map
is injective.
\end{proof}

The formula subtracting every exceptional prime in
\cite[Remark~1.7]{olano} assumes terminal singularities. For canonical
singularities the injection still uses $R$, whereas \eqref{eq:a} uses $I$.
Restricting the injection gives, even without polynomiality,
\[
 a(V)\ \ge\ \sum_{i\in R\setminus I}h^{2,0}(D_i)\ \ge\ 0 .
\]
For $U_+=M\setminus\bigcup_{i\in I} D_i$ the weight-four row of
Deligne's spectral sequence \cite[\S3.2]{del2} in type $(3,1)$ is
the two terms of $\gamma_I$. The term at depth $r$ is
$H^{4-2r}(D_I^{(r)})(-r)$, where
$D_I^{(r)}=\coprod_{J\subseteq I,\,|J|=r}D_J$ and
$D_I^{(0)}=M$. Depth two would require type $(1,-1)$ before the
twist. By degeneration at $E_2$ the cokernel is
$(\Gr^W_4 H^4(U_+))^{3,1}$ and the kernel is
$(\Gr^W_4 H^3(U_+))^{3,1}$. Lemma~\ref{lem:inj} and \eqref{eq:a}
now prove \eqref{eq:pure} and finish Theorem~\ref{thm:threshold}.

\section{Which data can be held fixed?}\label{sec:open}

Let $U\subseteq V^\circ$ be a nonempty open set. Identify $U$ with
its preimage in $M\setminus D\subseteq U_+$, and put $F=M\setminus U$.
In general $F$ contains more than the positive exceptional divisors.
There are two distinct issues. One is which terms cancel in comparing
two completions. The other is how to recover $a$ from $U$.

\subsection{The excluded strata}

With the notation of \eqref{eq:closed}, additivity gives
\begin{equation}\label{eq:exclude}
 Q_F=\sum_{J\subseteq R}\Ec(F\cap D_J^\circ)\prod_{i\in J}\phi_i,
 \qquad \Est(V)=\Ec(U)+Q_F .
\end{equation}
The term with $J=\varnothing$ includes the part of the ordinary
boundary outside the exceptional locus. Points on overlaps have the
weight of their full set of exceptional labels.

For two choices write $\Delta$ for the second value minus the first.
Then $\Delta\Est(V)=\Delta\Ec(U)$ exactly when $\Delta Q_F=0$.
For example, it suffices to match the compactly supported polynomials
of the labelled strata with their discrepancies, or the corresponding
closed intersections by inclusion--exclusion. A list of abstract
divisors alone does not specify the intersections. If each excluded
set is a disjoint union of divisors with matched weights, individual
isomorphisms suffice.

Fixing $\delta$ alone requires less. One can fix the sums in
\eqref{eq:delta}, or, assuming polynomiality in Theorem~\ref{thm:threshold},
just the residue in \eqref{eq:res}. Since $\Ec(U)$ is polynomial, the
latter comes entirely from $Q_F$. In particular, if $\Delta Q_F=0$,
then $\Delta\Est(V)$ is polynomial and its $p-q=2$ terms satisfy the
functional equation of Section~\ref{sec:proof}. Hence
\begin{equation}\label{eq:diff}
 \Delta a=[u^3v]\Delta\Ec(U)=[u^4v^2]\Delta\Ec(U),\qquad
 [u^4v^2]\Delta\Est(Y)=2\Delta a .
\end{equation}
This does not prove that either function is polynomial.
On each sixfold the open contribution at $(4,2)$ is
$[u^4v^2]\Ec(U)+[u^3v]\Ec(U)$. The two terms can differ.

\subsection{The actual interior}

Let $A_j$ be the prime divisorial components of $F$ other than the
$D_i$ for $i\in I$. Thus the $A_j$ include crepant exceptional
divisors as well as the additional boundary. For any such component
use a smooth projective resolution $\widehat A_j$. Put
\[
 r_F=\sum_j h^{2,0}(\widehat A_j),\qquad
 P_U=\dim(\Gr^W_4 H^4(U))^{3,1},\qquad
 K_U=\dim(\Gr^W_4 H^3(U))^{3,1}.
\]

\begin{proposition}\label{prop:open}
For the specified interior, even if the added boundary is singular,
\begin{equation}\label{eq:open}
 \boxed{\ a(V)=[u^4v^2]\Ec(U;u,v)+r_F=P_U+r_F-K_U\ } .
\end{equation}
Thus $[u^4v^2]\Ec(U)$ measures $a$ exactly when $r_F=0$. The equality
$a=P_U$ holds exactly when the additional Gysin images lie in the
image from the positive exceptional primes.
\end{proposition}
\begin{proof}
In $[u^4v^2]\Ec(F)$ every closed set of dimension at most three is
invisible, since compactly supported Hodge indices are bounded by
dimension. We can therefore discard overlaps and replace each
divisorial component $C$ by its resolution $\widehat C$. By duality
and symmetry $[u^4v^2]\Ec(\widehat C)=h^{2,0}(\widehat C)$. Subtract
these terms from $[u^4v^2]\Ec(M)=h^{3,1}(M)$ and apply \eqref{eq:a}.

For the second equality we keep track of the maps. Write
$H^i_{3,1}(U)=(\Gr^W_4 H^i(U))^{3,1}$. There is an exact sequence
\begin{equation}\label{eq:row}
 0\longrightarrow H^3_{3,1}(U)\longrightarrow
 \bigoplus_C H^{2,0}(\widehat C)
 \xrightarrow{\ \gamma_F\ } H^{3,1}(M)
 \longrightarrow H^4_{3,1}(U)\longrightarrow 0 ,
\end{equation}
where the maps in the sum are pushforwards for $\widehat C\to M$
with the same shift as in Lemma~\ref{lem:inj}. For a simple normal crossings
boundary this is the weight row used above. In general take type
$(2,4)$ of $\Gr^W_6$ in the localization sequence
\[
 H^5(F)\to H_c^6(U)\to H^6(M)\to H^6(F)\to H_c^7(U)\to H^7(M).
\]
The outer terms vanish in this weight by properness of $F$ and purity
of $M$. Pullback identifies the indicated piece of $H^6(F)$ with
$\bigoplus_C H^{2,4}(\widehat C)$. Indeed, after removing sets of
dimension at most three on both sides the disjoint resolutions give
an isomorphism, and the removed sets have no type $(2,4)$ in any degree.
Strictness for mixed Hodge structures and duality on $U,M,\widehat C$
give \eqref{eq:row} \cite{del2,del3}. Here type $(2,4)$ pairs with
$(3,1)$ on a fivefold and with $(2,0)$ on a fourfold.

The positive summands map injectively. Thus
$a-P_U=r_F-K_U$ is exactly the rank of the other images modulo theirs.
\end{proof}

In particular, when $r_F=0$ we have $K_U=0$ and
$a=P_U=[u^4v^2]\Ec(U)$. More generally the compactly supported coefficient
is the difference $P_U-K_U$. Under polynomiality the comparison with
a prescribed interior can be made directly from
\[
 \hst^{4,2}(Y)=\delta(V)+2r_F+2[u^4v^2]\Ec(U).
\]
The correction $r_F$ uses the marking of the positive exceptional
primes, information which need not be given by an unlabelled boundary.

\section{Three lifts of one action}\label{sec:lifts}

Fix the cubic $f_3=\sum_{i=1}^5 x_i^3$ and consider the fourfold
\begin{equation}\label{eq:X}
 X=\{s^3 f_3(x)+G_6(x)=0\}\subset\PP^5,\qquad
 G_6(x)=\sum_{i=1}^5 c_i x_i^6,\qquad (c_i)=(2,1,3,5,7).
\end{equation}
Put $p=[1:0:\cdots:0]$, $W=\Bl_p X$, and denote the exceptional divisor
by $D$ and the boundary $s=0$ by $Z$. We use the same letter for its
strict transform. In the space $\PP^4$ of directions they are given
by $f_3=0$ and $G_6=0$, respectively. On $W$ they are disjoint.

Let $G=\mu_3$ with generator $\sigma$ and $\zeta=\exp(2\pi i/3)$.
Fix a connected \'etale $G$-cover $\pi:T\to B$ of a smooth projective
curve of genus $g\ge1$ and a degree-one line bundle $N$ on $B$.
For $k=0,1,2$ let $\sigma$ fix $s$ and multiply $x_i$ by
$\zeta^{w_i}$ for
\begin{equation}\label{eq:weights}
 w=w^{(k)}=(k,k,k,k,k+1)\pmod 3,\qquad
 \text{in order } 00001,\ 11112,\ 22220 .
\end{equation}
These actions preserve the equation and lift to $W$. They induce
one projective action on the directions. On the affine chart $s=1$
a general line $x=r\xi$ through $p$ meets the interior where
$r^3=-f_3(\xi)/G_6(\xi)$. The extra scalar permutes these three roots.

Since $G$ acts freely on $T$, equivariant line bundles descend by
taking diagonal quotients. Give $\pi^*N$ its pullback linearization and
write $\OO_X(3)_{w^{(k)}}$ for $\OO_X(3)$ with the coordinate linearization
induced by $w^{(k)}$. Set
\begin{equation}\label{eq:family}
 \begin{split}
 V_k&=(T\times X)/G,\qquad M_k=(T\times W)/G,\\
 \cL_k&=\bigl(\pi^*N\boxtimes\OO_X(3)_{w^{(k)}}\bigr)/G,\qquad
 Y_k=\PP_{V_k}(\OO\oplus\cL_k).
 \end{split}
\end{equation}
Here $\PP$ parametrizes one-dimensional quotients.
Denote the descents of $Z,D$ by $\cZ,\cD$
and put $U_k=M_k\setminus(\cZ\sqcup\cD)$.

\begin{theorem}\label{thm:lifts}
For the fixed data above the $V_k$ and $Y_k$ are projective Gorenstein
terminal fivefolds and sixfolds, respectively. All three $\Est(Y_k;u,v)$
are polynomial. The abstract boundaries over $B$ are identified across
the three lifts, as are the exceptional divisors on the chosen
resolutions, separately in each dimension. Their weighted contributions
agree term by term. Under these identifications the two normal lines
change by opposite twists of order three.

At $g=30$ the common $\delta$ is $-145$, and in the order
\eqref{eq:weights} one has
\begin{equation}\label{eq:values}
 \bigl(a(V_k)\bigr)_k=(70,161,154),\qquad
 \bigl(\hst^{4,2}(Y_k)\bigr)_k=(-5,177,163).
\end{equation}
For general $g$ the pattern $(-,+,+)$ occurs precisely for
$30\le g\le62$.
\end{theorem}

We prove the geometric assertions here and compute the multiplicities
in Section~\ref{sec:counts}. For later use, the geometric and numerical
arguments work for any fixed tuple of positive real $c_i$.

\subsection{The resolution and the cover}

The diagonal hypersurfaces $D,Z$ in the direction space are smooth
and transverse. Dependent gradients at a common point would force all
$c_i x_i^3$ for nonzero coordinates to equal one nonzero number.
Then $f_3$ would be that number times a positive sum of reciprocals,
a contradiction. On $s=1$, a singularity away from $p$ would have
$f_3+G_6=3f_3+6G_6=0$ by Euler's formula and dependent gradients.
At $s=0$ smoothness follows from $Z$. Thus $p$ is the only singularity.
The hypersurface is reduced and irreducible since a repeated component
or the intersection of two components would give a positive-dimensional
singular locus. It is normal by Serre's criterion and Gorenstein by
adjunction.

In a blowup chart $x=r\xi$, $\xi_i=1$, the strict transform is
$f_3(\xi)+r^3G_6(\xi)=0$. Smoothness of $D$ gives smoothness along
$r=0$. In $P=\Bl_p\PP^5$ write $H$ for the hyperplane pullback and
$E_0$ for the exceptional divisor. We have
\[
 W\sim6H-3E_0,\qquad K_P=-6H+4E_0,\qquad
 K_W=(W\to X)^*K_X+D .
\]
Thus the sole exceptional prime has discrepancy $1$. Any further
exceptional prime over the smooth $W$ has positive discrepancy over
$W$ and nonnegative order on $D$, so $X$ is terminal. Also $W$ is
ample in $P$. Indeed $P$ is the graph closure of projection from $p$
in $\PP^5\times\PP^4$ and $2H-E_0$ restricts from $\OO(1,1)$.

Covers as above exist for every $g\ge1$ by taking a nontrivial line
of order three in $\operatorname{Pic}^0(B)$ and trivializing its cube.
For a concrete genus-$30$ choice take the smooth model of
$y^3=x^{31}-1$ and normalize it in the extension $z^3=x-1$.
The map $x$ has degree three with $32$ totally ramified points, giving
genus $30$ by Riemann--Hurwitz. The divisor of $x-1$ is
$3(P_1-P_\infty)$, so the second cover is unramified. It is connected
because $P_1-P_\infty$ cannot be principal on a curve of positive
genus. One can take $N=\OO_B(P_\infty)$.

The action on $T$ is free. After the \'etale base change $T\to B$,
the fivefold resolution $M_k\to V_k$ becomes the product
$\mathrm{id}_T\times(W\to X)$. For the sixfold the base change gives
the projectivization of a rank-two bundle over $T\times X$,
\[
 Y_k\times_B T\simeq
 \PP_{T\times X}\bigl(\OO\oplus(\pi^*N\boxtimes\OO_X(3))\bigr).
\]
The quotients are projective by finite group descent of an ample
bundle (tensor its translates). Normality, the Gorenstein property
and the discrepancy computation hold \'etale locally. Thus
$M_k\to V_k$ is a resolution with just the prime $\cD$ of discrepancy
one. Pulling back the rank-two bundle in \eqref{eq:family} to $M_k$
and projectivizing resolves $Y_k$. Applying \eqref{eq:bundle} gives
\begin{align}
 \Est(V_k)&=\Ec(U_k)+\Ec(\cZ)+\Ec(\cD)/(1+t),\label{eq:three}\\
 \Est(Y_k)&=(1+t)\Ec(U_k)+(1+t)\Ec(\cZ)+\Ec(\cD)
             =(1+t)\Ec(M_k)-t\Ec(\cD).\label{eq:poly}
\end{align}
The second line proves polynomiality for every genus in question.

\subsection{The divisors and their embeddings}\label{sec:lines}

Scalar multiplication of the $x_i$ disappears on both $Z$ and $D$.
The identities on $T\times Z$ and $T\times D$ therefore descend over
$B$ for all three lifts. On $Z$ the change of linearization of
$\OO_X(3)$ is trivial since the scalar has cube one. At $p$ the
section $s^3$ gives an equivariant trivialization. Hence the boundary
projective bundles agree, and the exceptional projective bundles are
all $\PP_{\cD}(\OO\oplus\pi_{\cD}^*N)$, with
$\pi_{\cD}:\cD\to B$. Equations \eqref{eq:three}--\eqref{eq:poly}
give separate equality of the two excluded terms.

For an integer $j$ let $L_j$ on $B$ be the descent of $T\times\CC$
with action $(t',z)\mapsto(\sigma t',\zeta^j z)$. In the chart
$x_i\ne0$ a normal coordinate at infinity is $s/x_i$. At the
exceptional divisor it is $x_i/s$ in the corresponding blowup chart.
The scalar shift from $0$ to $k$ thus gives
\begin{equation}\label{eq:normals}
 \begin{split}
 N_{\cZ/V_k}&\simeq N_{\cZ/V_0}\otimes\pi_{\cZ}^* L_{-k},\\
 N_{\cD/M_k}&\simeq N_{\cD/M_0}\otimes\pi_{\cD}^* L_k .
 \end{split}
\end{equation}
The same formulas pull back to the sixfolds and their resolutions.
For $3\nmid j$, $L_j$ has cube trivial and no section, since all
regular functions on $T$ are constant. The projections to $B$ of
the indicated divisors have direct image of the structure sheaf
$\OO_B$, as one sees after base change to $T$. Hence these pullbacks
still have exact order three. Their integral first Chern classes
vanish since $\deg L_j=0$ on the curve. Fixing those classes loses
the distinction in \eqref{eq:normals}.

\section{Computing the crossing}\label{sec:counts}

\subsection{Descent to a curve}

Let $A$ be a smooth projective $G$-variety and let $\sigma$ act on cohomology
by pullback. Put $\Ec^G(A;u,v)=\sum_{p,q}(-1)^{p+q}\dim H^{p,q}(A)^G\,u^pv^q$. Then
\begin{equation}\label{eq:descent}
 \Ec((T\times A)/G;u,v)
   =(1+t-(u+v))\Ec^G(A;u,v)-(g-1)(u+v)\Ec(A;u,v).
\end{equation}
Indeed the eigensheaves in $\pi_*\OO_T$ are the trivial line and
two nontrivial inverse lines of order three. Riemann--Roch gives
multiplicities $g,g-1,g-1$ in $H^{0,1}(T)$ and conjugation gives
the same in $H^{1,0}(T)$. The other two Hodge spaces of $T$ are
trivial representations. Taking invariants in the K\"unneth formula
pairs each character with its inverse, giving \eqref{eq:descent}
by finite \'etale transfer.

For weak Lefschetz on $W\subset P$ recall that the blowup $P$ has
only diagonal Hodge types, generated by the ambient and exceptional
classes. Hence $H^{2,0}(W)=H^{2,1}(W)=H^{3,0}(W)=0$. For $Z,D$
weak Lefschetz gives $h^{1,0}=h^{2,0}=0$, and $h^{3,0}(D)=0$ by
adjunction. Thus $\cZ,\cD$ both have $h^{2,0}=0$, so $r_F=K_{U_k}=0$
in Proposition~\ref{prop:open}. Applying \eqref{eq:descent} and
\eqref{eq:a}--\eqref{eq:delta} gives
\begin{equation}\label{eq:alpham}
 \begin{split}
 a(V_k)&=[u^4v^2]\Ec(U_k)=h^{3,1}(M_k)=
        \dim H^{3,1}(W)^G=:\alpha_k,\\
 -\delta(V_k)&=h^{3,1}(\cD)=m+(g-1)h^{2,1}(D),\qquad
 m=\dim H^{2,1}(D)^G .
 \end{split}
\end{equation}
The first line is independent of the genus, the second of the lift.

\subsection{A residue calculation on the resolution}

For a smooth degree-$\nu$ diagonal hypersurface in $\PP^{n-1}$
with coordinate weights $w_i$ preserving its equation, Griffiths'
residue description \cite{griff} gives the primitive type
$(n-1-j,j-1)$ from the Jacobian ring in degree $j\nu-n$. In the cases
below $\nu$ is a multiple of three. The monomial with exponents $a_i-1$
in the numerator of the pole-order-$j$ form has
\begin{equation}\label{eq:residues}
 1\le a_i\le \nu-1,\qquad \sum_i a_i=j\nu,\qquad
 \text{character exponent }\ \sum_i w_i a_i\pmod 3 .
\end{equation}
The upper bound comes from the partial derivatives. The determinant
of the projective volume form adds $\sum_i w_i$ to the numerator
weight. This shift is nonzero modulo three for the first and third lifts.

On the five direction coordinates the exponent reduces to $a_5$
modulo three. For $D$ in type $(2,1)$ the sum is six with five
entries in $\{1,2\}$. Thus $h^{2,1}(D)=5$ and $m=0$. For $Z$ in
type $(3,0)$ the sum is six, giving five monomials, none invariant.
For type $(2,1)$ the sum is twelve and the entries are at most five.
The full count is $\binom{11}{4}-5\binom{6}{4}=255$. Invariance
requires $a_5=3$, giving $\binom{8}{3}-4=52$ possibilities.

For $W$ we justify the correction to the smooth sextic count. Denote
by $S$ a smooth nearby sextic in the family
\[
 s^3 f_3(x)+G_6(x)+\lambda^3s^6=0 ,
\]
and put $R_3=\{f_3(x)+z^3=0\}\subset\PP^5$. Both extra coordinates
$s,z$ have weight zero. Let $b_k$ and $e_k$ be the invariant
$(3,1)$ dimensions on $S$ and $R_3$, respectively.

\begin{lemma}\label{lem:smooth}
For the action $w^{(k)}$ one has $\alpha_k=b_k-e_k-m$.
\end{lemma}
\begin{proof}
Blow up the family at $(p,0)$ with trivial action on $\lambda$.
In the affine chart $s=1$, put $x=r\xi$, $\xi_i=1$,
$\lambda=rz'$. The equations are
\[
 f_3(\xi)+(z')^3+r^3G_6(\xi)=0,\qquad \lambda=rz' .
\]
Here $z'$ has chart weight $-w_i$ since $r$ has weight $w_i$.
In the $\lambda$-direction chart the equation is
$f_3(\xi)+1+\lambda^3G_6(\xi)=0$. The reduced central fibre is
$W\cup_D R_3$. Smoothness of $D$ makes $r,z'$ local coordinates
among a system of parameters at the crossing. Off the crossing
the morphism is smooth near the central fibre, by the smoothness of
the components and the charts. Thus the total space is smooth there
and the only nearby critical points are over zero. By properness we
can shrink the base to a smooth connected neighbourhood of zero
with smooth noncentral fibres.

Write $\chi^p(A)=\sum_i(-1)^i[H^i(A,\Omega_A^p)]$ in the
representation ring. For this family
\begin{equation}\label{eq:chi}
 \chi^3(S)=\chi^3(W)+\chi^3(R_3)-\chi^3(D)+\chi^2(D).
\end{equation}
Here is the gluing calculation. Take the third exterior power of
the relative logarithmic cotangent bundle, obtained by quotienting
absolute log one-forms by the pullback of log one-forms on the base.
The relation $d\log r+d\log z'=0$ makes the quotient locally free.
It restricts in degree three to ordinary forms on $S$ and to log
forms along $D$ on each component. On $D$ the degree-three bundle
has successive pieces $\Omega_D^3$ and $\Omega_D^2$ by residue.
There is no extra character since both branches are preserved and
the logarithmic differentials are unchanged by constant scalings.

The family is flat by the local model. The equivariant Euler
characteristic of a vector bundle on its fibres is constant, since
the derived direct image is perfect over the smooth base, commutes
with derived base change and splits by the character projectors.
In the normalization sequence on the central fibre, each component
contributes its $\chi^3$ plus $\chi^2(D)$ by the residue sequence.
Subtracting $\chi^3(D)+\chi^2(D)$ for the overlap proves \eqref{eq:chi}.

Take invariant dimensions. Weak Lefschetz and duality on $S,R_3,W$
give respectively $-b_k-1,-e_k-1,-\alpha_k-2$ for $\chi^3$.
In particular $H^{3,3}(W)$ is dual to the two invariant divisor
classes. On $D$ the corresponding values for $\chi^3,\chi^2$ are
$-1,1-m$. Substitution gives the assertion.
\end{proof}

To compute $b_k$ we may use the diagonal smooth sextic in six
variables. The smooth locus in the vector space of invariant sextics
is a nonempty Zariski open, hence connected. On the smooth proper
family the Hodge bundles split by character projectors with locally
constant ranks. This justifies using \eqref{eq:residues} for the
nearby fibre without asserting an isomorphism of Hodge structures.

In \eqref{eq:residues} let $a_6$ be the shifted exponent of the sixth
variable. For type $(3,1)$ the pole order is $j=2$, the sum is $2\nu$
and the weight is $a_5-ka_6$ modulo three. For the cubic all six entries
are one, so $e_k$ equals one precisely when $k=1$. For the sextic
put $C_n=[x^n](x+\cdots+x^5)^4$. The contribution for fixed $a_6$ is
\begin{equation}\label{eq:finite}
 B_{k,a_6}=\sum_{\substack{1\le a_5\le5\\ a_5\equiv ka_6\pmod3}}C_{12-a_5-a_6},
 \qquad b_k=\sum_{a_6=1}^{5}B_{k,a_6}.
\end{equation}
In the required range $C_n=0$ for $n<4$ and
$(C_4,\ldots,C_{10})=(1,4,10,20,35,52,68)$. For instance
$B_{1,1}=C_{10}+C_7=88$. This gives Table~\ref{tab:residues}.

\begin{table}[htbp]
\centering
\begin{tabular}{ccrrrrrrrr}
\toprule
$k$ & $w^{(k)}$ & $B_{k,1}$ & $B_{k,2}$ & $B_{k,3}$ & $B_{k,4}$ & $B_{k,5}$
    & $b_k$ & $e_k$ & $\alpha_k$\\
\midrule
$0$ & $00001$ & 35 & 20 & 10 & 4 & 1 & 70 & 0 & 70\\
$1$ & $11112$ & 88 & 39 & 10 & 21 & 4 & 162 & 1 & 161\\
$2$ & $22220$ & 62 & 62 & 10 & 10 & 10 & 154 & 0 & 154\\
\bottomrule
\end{tabular}
\caption{Invariant residues for the three lifts. The last column
uses Lemma~\ref{lem:smooth} with $m=0$.}\label{tab:residues}
\end{table}

\subsection{A common threshold and three genus cutoffs}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:lifts}]
Put $\ell=5(g-1)$. By \eqref{eq:alpham} we have $\delta=-\ell$.
In fact $\Ec(D;u,v)=(1+t)(1+t^2)-5t(u+v)$ and
$\Ec^G(D;u,v)=(1+t)(1+t^2)$. By \eqref{eq:descent} and then
\eqref{eq:poly} at $v=-1/u$ (so $t=-1$),
\[
 \begin{aligned}
 \Ec(\cD;u,v)&=(1+t-g(u+v))(1+t)(1+t^2)+\ell t(u+v)^2,\\
 \Est(Y_k;u,-1/u)&=-\ell(u-u^{-1})^2 .
 \end{aligned}
\]
The reduced denominator of $\Est(V_k)$ is
therefore $1+t$ for $g>1$ and $1$ for $g=1$.

The common threshold at genus $g$ is $5(g-1)/2$.
At $g=30$, \mbox{$70<145/2<154<161$} proves \eqref{eq:values}.
For a fixed lift negativity means $g>g_k^*=1+2\alpha_k/5$, since
\begin{equation}\label{eq:genus}
 \bigl(\hst^{4,2}(Y_k)\bigr)_k
   =(145-5g,\,327-5g,\,313-5g).
\end{equation}
The cutoffs $29,327/5,313/5$ give the following signs in the order \eqref{eq:weights}.
\begin{equation}\label{eq:intervals}
\begin{array}{c|ccccc}
 g & 1\le g\le28 & 29 & 30\le g\le62 & 63\le g\le65 & g\ge66\\
 \hline
 \text{signs} & (+,+,+) & (0,+,+) & (-,+,+) & (-,+,-) & (-,-,-)
\end{array}
\end{equation}
Strict sign reversal occurs for $\{0,1\}$ in genera $30$--$65$,
for $\{0,2\}$ in genera $30$--$62$ and for $\{1,2\}$ in genera $63$--$65$.
\end{proof}

\paragraph{Where the change occurs.}
By duality $[u^4v^2]\Ec(\cZ)=[u^4v^2]\Ec(\cD)=0$. The residue counts
and \eqref{eq:descent} give
\[
 [u^3v]\Ec(\cZ)=52+(g-1)(255+5)=:\beta(g),\qquad [u^3v]\Ec(\cD)=\ell.
\]
Subtracting $\Ec(\cZ)$ and $\Ec(\cD)$ from $\Ec(M_k)$ yields
\[
 [u^4v^2]\Ec(U_k)=\alpha_k,\qquad [u^3v]\Ec(U_k)=\alpha_k-\beta(g)-\ell .
\]
Multiplication by $1+t$ adds these two coefficients at $(4,2)$.
Thus in \eqref{eq:poly} the boundary contributes $\beta(g)$, the interior
$2\alpha_k-\beta(g)-\ell$ and the weighted exceptional divisor zero.
The latter divisor still determines the $t=-1$ residue of $V_k$.

\begin{table}[htbp]
\centering
\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccrrrrrr}
\toprule
 & & \multicolumn{2}{c}{Fivefold interior} &
 \multicolumn{3}{c}{Sixfold contributions at $(4,2)$} & Total\\
\cmidrule(lr){3-4}\cmidrule(lr){5-7}
$k$ & $w^{(k)}$ & $[u^4v^2]\Ec(U_k)$ & $[u^3v]\Ec(U_k)$ &
boundary & interior & exceptional & $\hst^{4,2}(Y_k)$\\
\midrule
$0$ & $00001$ & 70 & $-7667$ & 7592 & $-7597$ & 0 & $-5$\\
$1$ & $11112$ & 161 & $-7576$ & 7592 & $-7415$ & 0 & 177\\
$2$ & $22220$ & 154 & $-7583$ & 7592 & $-7429$ & 0 & 163\\
\bottomrule
\end{tabular}
\caption{At $g=30$ the sixfold terms in column order are the
$u^4v^2$ coefficients of $(1+t)\Ec(\cZ)$, $(1+t)\Ec(U_k)$ and $\Ec(\cD)$,
by \eqref{eq:poly}. Only for $k=0$ is the interior term below $-7592$.}\label{tab:open}
\end{table}

Relative to $k=0$ in Table~\ref{tab:open}, the changes in
$\hst^{4,2}$ are $182$ and $168$. By \eqref{eq:descent} and \eqref{eq:poly},
$\Delta\Est(Y_k;u,v)=(1+t)(1+t-(u+v))\Delta\Ec^G(W;u,v)$,
where $\Delta$ compares $w^{(k)}$ with $w^{(0)}$.
Let $P(A)$ be the unsigned primitive middle Hodge polynomial. The identity
\[
 \Ec(W;u,v)=(1+t)(1+t+t^2+t^3)+P(S)-P(R_3)-(u+v)P(D)
\]
holds also on taking invariants. Indeed \eqref{eq:chi} holds with $3,2$ replaced by $p,p-1$.
We have $\sum_p(\dim\chi^p(A))u^p=\Ec(A;-u,1)$, with $\Ec^G(A;-u,1)$
for invariant dimensions.
For $S,R_3,W$ we may use $(u,-1)$ in both cases since odd cohomology vanishes.
For $D$ the primitive part of $\Ec(D;-u,1)$ is $P(D)|_{v=-1}$,
which enters with factor $1-u=-(u+v)|_{v=-1}$ upon summation. This proves the formula
at $v=-1$. Weak Lefschetz and duality give both sides off degree four,
and evaluation at $v=-1$ is injective on homogeneous polynomials of degree four.

\section{Fixing the excluded neighbourhoods}\label{sec:strong}

To keep the normal lines fixed we modify the smooth interior of a
symmetric model. For the use of blowups of the smooth locus to vary
a different coefficient see \cite[\S2.4]{fivefold}. Here two actions
lift to the same modification and act differently on the new classes.

\begin{theorem}\label{thm:strong}
Let $B$ be a smooth projective curve of genus $30$, $\pi:T\to B$ a
connected \'etale cover with group $G=\mu_3$, and $N$ a line bundle
of degree one on $B$.
On the symmetric sextic $X=\{s^3\sum_{j=1}^5 x_j^3+\sum_{j=1}^5 x_j^6=0\}
\subset\PP^5$ put $p=[1:0:\cdots:0]$ and $Z=X\cap\{s=0\}$.
For $i=5,1$ let $\rho_i$ multiply $x_i$ alone by a fixed primitive
cube root of unity $\zeta$. These rotations, conjugate on $X$, lift to a common
modification $\mu:X'\to X$ by two blowups away from $p$ and $Z$, with
$X'$ projective terminal Gorenstein. Mark the nonample boundary $Z'=\mu^*Z$.
Write $W'=\Bl_p X'$ with exceptional divisor $D$, using $Z'$ also
for its strict transform.

Let a fixed generator of $G$ act by $\rho_i$ on the fibre. Take the
diagonal quotients $V'_i=(T\times X')/G$, $M'_i=(T\times W')/G$ and set
\[
 \cL'_i=\bigl(\pi^*N\boxtimes\mu^*(\OO_X(3)_{\rho_i})\bigr)/G,
 \qquad Y'_i=\PP_{V'_i}(\OO\oplus\cL'_i),
\]
where the line bundle descends as in \eqref{eq:family}, now with the
coordinate linearization induced by $\rho_i$.
In $V'_i$ the marked boundary and singular locus are the descents
of $Z'$ and $p$, respectively. Their union has isomorphic Zariski
neighbourhoods over $B$ in the two fivefolds, compatible with the
resolutions $M'_i\to V'_i$ and the projectivizations. The normal
lines of the boundaries and of the exceptional divisors agree under
these identifications. Both $\Est(Y'_i;u,v)$ are polynomial, and
\begin{equation}\label{eq:pair}
 \delta(V'_5)=\delta(V'_1)=-145,\quad
 (a(V'_5),a(V'_1))=(70,73),\quad
 (\hst^{4,2}(Y'_5),\hst^{4,2}(Y'_1))=(-5,1).
\end{equation}
The two descents of the same open fibre $W'\setminus(D\sqcup Z')$
have different compactly supported Hodge--Deligne polynomials.
\end{theorem}

\begin{proof}
Here all $c_i=1$ in \eqref{eq:X}. The rotations commute and
$\tau=(1\,5)$ conjugates them on $X$, so before modification both
give the first row of Table~\ref{tab:open}.

On $s=1$ take $C=\{x_1^3=x_2^3=-1,\ x_3=x_4=x_5=0\}$.
The nine points lie on $X$ and are smooth since the first partial
derivative is $-3x_1^2\ne0$. They are fixed by $\rho_5$ and form three
free orbits under $\rho_1$. At each $c\in C$ the weights of $\rho_5$
on $T_cX$ are $(0,0,0,1)$ because the
differential of the equation removes one invariant direction.
Blow up $C$. The exceptional $\PP^3$ over $c$ parametrizes lines in
$T_cX$. At one point of each $\rho_1$-orbit choose the corresponding
homogeneous coordinates
and take the invariant quartic surface
\begin{equation}\label{eq:quartic}
 Q=\{y_1^4+y_2^4+y_3^4+y_1y_4^3=0\}\subset\PP^3 .
\end{equation}
Vanishing of the gradient would give $y_2=y_3=0$, $y_1y_4^2=0$
and $4y_1^3+y_4^3=0$, impossible projectively. Transport the surface
around each orbit by $\rho_1$. Commutation preserves $\rho_5$-stability.
Blow up the resulting disjoint union $\mathcal Q$ of nine surfaces.
Both actions lift to this single variety $X'$.

Since $C$ misses $p$ and $Z$, the same two blowups on $W$ give $W'$.
The new divisors lie in the smooth interior of $X'$, where $W'\to X'$
is an isomorphism. The cubic $D$ remains the sole exceptional prime,
of discrepancy one, so the singularity, descent and polynomiality
arguments of Section~\ref{sec:lifts} apply.

Remove $C\cup\tau C$ from $X$. This finite set is stable under both
rotations and $\tau$. Both centres lie over $C$, so $\mu$ is an
isomorphism over the remaining open containing $p$ and $Z$. There
$\tau$ intertwines the actions, lifts at $p$ and identifies the
linearized $\OO_X(3)$ by coordinate permutation. Thus
$\mathrm{id}_T\times\tau$ descends to the required local isomorphisms,
including those of the projective bundles. This comparison is local,
as $\tau C$ is disjoint from the first centre $C$.

It remains to count the change in $a$. The blowup of a smooth centre
of codimension $d$ adds $(t+\cdots+t^{d-1})\Ec(\text{centre})$ by
additivity and the projective bundle formula. Apply this on the
descended resolutions, where the modifications are blowups by
\'etale base change. The first centres descend to curves of codimension
four, contributing nothing at $(3,1)$. The second centre for action
$i$ descends to $A_i=(T\times\mathcal Q)/G$ of codimension two.
It contributes $[u^3v](t\Ec(A_i))=h^{2,0}(A_i)$. As each $Q$ has
$h^{1,0}=0$ by weak Lefschetz and $h^{2,0}=1$ by adjunction, this is
$\dim H^{2,0}(\mathcal Q)^G$ by K\"unneth and transfer.

For $\rho_5$ the residue generating the holomorphic two-forms on
each surface has pullback character $\zeta$, the determinant of the
coordinate action in \eqref{eq:quartic}. The equation is invariant.
For $\rho_1$ the three lines in each free orbit form a regular
representation, with one invariant line. The two increments are
therefore $0$ and $3$. The excluded data still give $\delta=-145$,
so Theorem~\ref{thm:threshold} proves \eqref{eq:pair}.

The descended boundaries still have $h^{2,0}=0$, so $r_F=0$.
By Proposition~\ref{prop:open} the two descended interiors have
different $u^4v^2$ coefficients in their Hodge--Deligne polynomials,
$70$ and $73$, so they cannot be isomorphic.
Both $Z'$ and $\mu^*\OO_X(3)$ have degree zero on curves contracted
by $\mu$, so neither is ample.
\end{proof}

\paragraph{Computational checks.}
The accompanying \nolinkurl{anc/check.py} recomputes the finite
residue counts, the descent and genus formulas, and the orbit counts
for the quartics. It uses exact integer arithmetic. The geometric
arguments above do not depend on its output.

\paragraph{AI disclosure.}
OpenAI~Codex assisted with drafting and computational verification.
Both Codex and Google~Gemini assisted with proof review.

\end{document}